\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathsf T}
\newcommand{\lt}{\tilde\lambda}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}December 24, 2026}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\lb}{\lambda}
\newcommand{\mt}{\tilde\mu}
\newcommand{\zb}{\bar z}
\newcommand{\kp}{\varkappa}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\sq}[1]{[#1]}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{S}
\DeclareMathOperator{\crr}{cr}
\newcommand{\shorttitle}{Where does the four-mass cell split in two?}
\hypersetup{pdftitle={Where does the four-mass cell split in two?},pdfauthor={Adam Guetz}}

\pdftrailerid{}
\begin{document}
\front{Where does the four-mass cell split in two?}{An explicit wall between the two roots}

\noindent Squaring is not one-to-one, because $2$ and $-2$ have the same square. If we cut the line at $0$, then it is one-to-one on each side. This paper makes such a cut in
a space of dimension 12 that comes from particle physics.

A scattering amplitude in planar $\mathcal N=4$ super Yang--Mills theory can be assembled from cells of the nonnegative Grassmannian. A map sends each cell to a space of
particle momenta. On the cells of the BCFW recursion this map is one-to-one \cite{Gal}. The \emph{four-mass cell}, which first appears for eight particles, is different. Its map
behaves like the square, and two points of the cell can give the same momenta. Stalknecht asks how to divide the cell into two smaller ones, one for each root, and calls this
an open question \cite[Section~7.4.3]{Sta}.

\textbf{We attach two positive numbers $z$ and $\bar z$ to each point of the cell and cut where $z=\bar z$.} Two points with the same momenta have the two numbers
exchanged. So the map is one-to-one on each side, and each side is an open ball of dimension 12. The two sides belong to the two solutions of the quadruple cut, up to two exceptional
situations that we describe. The cut has a price: for generic external data the wall meets a two-dimensional face of the cell in an arc of a smooth plane cubic, and so the closure of neither side is a positive geometry (Section~\ref{sec:boundary}).

\begin{figure}[ht]
\centering
\includegraphics[width=.42\linewidth]{halves.pdf}
\caption{The four-mass cell seen through its two cross-ratios, for one choice of external data. Each dashed segment joins two points of the cell that give the same
momenta. They are mirror images in the wall. Along each thin curve four size ratios change while eight slopes stay fixed (Section~\ref{sec:shape}), and the curve
crosses the wall at most once.}\label{fig:halves}
\end{figure}

\section{The cell and its wall}\label{sec:results}

\lead{The map}
The external data are two real $2\times8$ matrices $L$ and $\kp$ whose $2\times2$ minors are all positive. Multiply column $j$ of $\kp$ by $(-1)^j$ to get $K$. We
identify a matrix with its row space, and $\perp$ is the complement for the usual scalar product of $\R^8$. The map of the momentum amplituhedron \cite{DFLP} for
$n=8$ and $k=4$ is
\[
 \Phi(C)=(\lb,\lt),\qquad \lb=C\cap L^\perp,\quad \lt=C^\perp\cap K^\perp .
\]
In the notation of \cite{DFLP}, $L=\Lambda^\perp$ and $K=\tilde\Lambda^\perp$. The planes $\lb$ and $\lt$ hold the spinors of eight particles, and $\lb\lt^\T=0$ is
the conservation of momentum.

\lead{The cell}
Let $\cS$ be the set of all $C\in\Gr(4,8)$ that have a matrix whose $4\times4$ minors in the columns
\[
 2345,\qquad 4567,\qquad 1678,\qquad 1238
\]
are zero and whose other $66$ maximal minors are positive. This is the four-mass cell, of dimension $12$. In \cite{FGLS} it is called
$S_{\{6,5,8,7,10,9,12,11\}}$, and the only other one for $n=8$ is its rotation by one step.

\lead{Two cross-ratios}
We number columns by all integers with the rule $x_{j+8}=-x_j$, for $C$, $L$, $\kp$, $\lb$ and $\lt$. Put $P_i=\{2i,2i+1\}$ and $A_i=P_{i-1}\cup P_i$. So
$A_1,\dots,A_4$ are the four sets of columns above, beginning with $1238$. Up to a factor, $C$ contains exactly one vector $c_i$ with support in $A_i$, and
$C^\perp$ exactly one such vector $d_i$ (Section~\ref{sec:coordinates}). For vectors $u_1,\dots,u_4$ in the plane let $(ij)=\det(u_i,u_j)$ and
\[
 \crr(u_1,u_2,u_3,u_4)=\frac{(12)(34)}{(23)(14)} .
\]
It does not depend on the lengths of the vectors. We define
\begin{equation}\label{eq:z}
 z(C)=\crr(Lc_1,\dots,Lc_4),\qquad \zb(C)=\crr(Kd_1,\dots,Kd_4).
\end{equation}
Both numbers are positive. The first uses $C$ and $L$, the second $C^\perp$ and $K$. The \emph{wall} is the set $\{z=\zb\}$ in $\cS$, and the two \emph{halves} are
\[
 S^+=\{z<\zb\},\qquad S^-=\{z>\zb\}.
\]

\begin{theorem}\label{thm:wall}
If two different points $C,C'$ of $\cS$ have the same image, then $z(C')=\zb(C)$ and $\zb(C')=z(C)$. So $\Phi$ is one-to-one on $S^+$ and on $S^-$.
\end{theorem}

\begin{theorem}\label{thm:shape}
For all external data $S^+$ and $S^-$ are diffeomorphic to $\R^{12}$. The wall is a smooth hypersurface in $\cS$, diffeomorphic to $\R^{11}$. The map $\Phi$ sends each
half homeomorphically onto an open subset of the space of pairs $(\lb,\lt)$ with $\lb\subset L^\perp$, $\lt\subset K^\perp$ and $\lb\lt^\T=0$.
\end{theorem}

In particular neither half falls into pieces, and neither half is ever empty.

\lead{Quadruple cuts}
Write $\lb_j$ and $\lt_j$ for the columns of matrices of $\lb$ and $\lt$, and $\ang{ij}=\det(\lb_i,\lb_j)$, $\sq{ij}=\det(\lt_i,\lt_j)$. The dual points are
the $2\times2$ matrices with $x_{j+1}=x_j+\lb_j\lt_j^\T$, and $x_9=x_1$. Put $(x)^2=\det x$ and $X_{ij}=(x_i-x_j)^2$. Two points are \emph{null-separated} if
the square of their difference is $0$. Let $\cM$ be the set of all pairs of planes $\lb\subset L^\perp$, $\lt\subset K^\perp$ with $\lb\lt^\T=0$ that have matrices with
\begin{itemize}
\item $\ang{j\,j{+}1}>0$ and $\sq{j\,j{+}1}>0$ for all $j$, and $X_{ij}>0$ for $2\le j-i\le 6$,
\item $2$ changes of sign in $\ang{12},\ang{13},\dots,\ang{18}$ and $4$ in $\sq{12},\sq{13},\dots,\sq{18}$.
\end{itemize}
These are the conditions (6.133)--(6.136) of \cite{Sta}. The $X_{ij}$ are the planar Mandelstam variables.

A \emph{quadruple cut} is a real point $q$ that is null-separated from $x_2,x_4,x_6,x_8$. In the coordinates of \cite{FGLS} let
\begin{equation}\label{eq:label}
 \mathcal D(q)=\det\begin{pmatrix}1&1&1&1&1\\ x_2&x_4&x_6&x_8&q\end{pmatrix}.
\end{equation}
A quadruple cut is called $q^+$ if $\mathcal D(q)>0$ and $q^-$ if $\mathcal D(q)<0$ \cite[(5.5)]{FGLS}. There is at most one of each (Proposition~\ref{prop:plane}). For two different real cuts, formula
(B.33) of \cite{Sta} uses the same signs if $\varepsilon^{0123}=1$ and $W^2\ne0$ there. Only its normal term matters for this. Its vector $W$ is normal to the $3$-space through $x_2,x_4,x_6,x_8$, and by the formula $W\cdot(q^\pm-x_2)$ is
$\pm\frac14$ times a positive square root. By (B.34) this product is $\mathcal D(q)$. The papers \cite{FGLS,Sta} attach a region $\Delta(x)$ to a point of $\cM$, over which the one-loop amplitude is computed.
They describe by changes of sign when a quadruple cut is a vertex of $\Delta(x)$. We recall this test in Section~\ref{sec:vertex}, and \emph{vertex} always refers to it.

\begin{theorem}\label{thm:cut}
\begin{enumerate}
\item Let $(\lb,\lt)\in\cM$ be the image of a point of $S^+$. Then $q^+$ is a vertex of $\Delta(x)$. For $S^-$ the same holds with $q^-$.
\item Let $(\lb,\lt)\in\cM$. If $q^+$ is a vertex of $\Delta(x)$ and is not null-separated from any of $x_1,x_3,x_5,x_7$, then $(\lb,\lt)$ is the image of a point of
$S^+$. For $q^-$ the same holds with $S^-$.
\end{enumerate}
\end{theorem}

We read this as the division that \cite[Section~7.4.3]{Sta} asks for: one half has the images with the vertex $q^+$, the other those with the vertex $q^-$,
and in the examples below the images overlap in part. Section~\ref{sec:exceptions} describes the overlap and the two situations that the theorem leaves out.

\lead{In terms of momenta}
The two cross-ratios are the two solutions of one quadratic equation. For every point of $\cS$
\begin{equation}\label{eq:mandelstam}
 z\,\zb=\frac{X_{24}X_{68}}{X_{46}X_{28}}=:u,\qquad (1+z)(1+\zb)=\frac{X_{26}X_{48}}{X_{46}X_{28}}=:v .
\end{equation}
So $z$ and $\zb$ solve $t^2-(v-1-u)\,t+u=0$. The discriminant $(1-u-v)^2-4uv$ is the one under the square root of the four-mass box, and the wall is where this
square root vanishes. On $S^+$ the number $z$, which is computed from $C$ and $L$, is the smaller root, and on $S^-$ it is the larger one.

\lead{An example}
Let the columns of $L$ and of $\kp$ be $(1,j)^\T$ for $j=1,\dots,8$, and
\[
 C=\begin{pmatrix} 3&1&1&0&0&0&0&-1\\ 0&1&2&4&3&0&0&0\\ 0&0&0&1&3&5&4&0\\ -1&0&0&0&0&1&5&1\end{pmatrix}.
\]
Then $z=\frac{1053}{2104}\approx0.500$ and $\zb=\frac{32809}{76464}\approx0.429$, so $C$ lies in $S^-$. The image is in $\cM$, and a second point of the cell has the
same image. It lies in $S^+$ and has the two numbers exchanged.

\lead{Earlier work}
Ferro, Glew, \L{}ukowski and Stalknecht split the two four-mass cells by the sign in front of the square root in the two solutions, and saw in samples that the two images overlap
in part \cite[Section~4]{FGLS}. That the cell covers its image twice over the complex numbers, and that two of its positive points can have the same image, was noted by Lam
for the corresponding cell with $k=2$ \cite[Example~17.5]{Lam}. Equations for the branch locus, where the two solutions meet, are in \cite{PS,LLZ}. Akhmedova, Lam and Yost-Wolff found another cell of degree two on which
the map is one-to-one \cite{ALY}. Lam has recently shown that the whole amplituhedron is a closed ball for $m=4$ \cite{LamB}. Koefler, Pavlov and Sinn show, for $m=2$ and $4$, $k\ge3$, enough particles and generic data,
that the Grassmannian and the algebraic boundary of the amplituhedron form a pair of positive genus \cite{KPS}. This does not exclude a positive geometry in the sense used here. We did not find an earlier explicit
division of the four-mass cell. The accompanying program tests
Theorems~\ref{thm:wall} and~\ref{thm:cut}, the formulas \eqref{eq:mandelstam} and the examples with exact fractions, at 150 random points of the cell. Of Theorem~\ref{thm:shape} it tests only
how $z$ and $\zb$ move with the sizes, and it does not test Proposition~\ref{prop:k2}. A second program identifies the $16$ facets and the chain of cells in Section~\ref{sec:boundary} by their affine permutations, and tests the cubic for $30$ choices of external data and for Figure~\ref{fig:face}.

\section{Coordinates}\label{sec:coordinates}

Rows and pairs are numbered by all integers with $c_{i+4}=-c_i$ and $d_{i+4}=-d_i$. With the rule $x_{j+8}=-x_j$ the maximal minors of a $4\times8$ matrix are the same
in every window of eight consecutive columns, and so are the signs of the minors of $L$ and $\kp$.

\begin{lemma}\label{lem:cell}
\begin{enumerate}
\item Let $C\in\cS$. The vectors of $C$ with support in $A_i$ form a line. It contains a vector $c_i$ with positive entries $a_i\in\R^2$ on $P_{i-1}$ and
$b_i\in\R^2$ on $P_i$. The vectors $c_1,\dots,c_4$ are a basis of $C$, and $D_i:=\det(b_i,a_{i+1})>0$ for all $i$.
\item Conversely, positive vectors $a_i,b_i$ $(i=1,\dots,4)$ with $D_i>0$ give a point of $\cS$.
\end{enumerate}
So $\cS$ is the space of all such $(a_i,b_i)$ up to positive scaling of the four rows.
\end{lemma}

\begin{proof}
(ii) We list all maximal minors of the matrix with the rows $c_1,\dots,c_4$. One column from each pair gives a sum of two products, $\prod b+\prod a$, where each row
contributes an entry of $b_i$ in the first and of $a_i$ in the second. Both columns of $P_i$ can only use the rows $i$ and $i+1$, and give the factor $D_i$. If the
other two columns come from different pairs, then each of them has one possible row, and the minor is $D_i$ times two entries. If they are the opposite pair, the minor
is $D_iD_{i+2}$. If they are a neighboring pair, three rows are left for four columns, and the minor is $0$. These are the four listed minors, and the other
$66$ are positive.

(i) The columns in $A_{i+2}$ have rank less than $4$. Any three of them together with a column of $A_i$ are independent, because only the four listed minors vanish. So
the columns in $A_{i+2}$ have rank $3$, and the vectors of $C$ that vanish on $A_{i+2}$ form a line. The determinants of one variable column and three fixed columns of
$A_{i+2}$ give such a vector. In a window that begins with $A_i$ its entries on $A_i$ are positive minors. The minor of $c_1,\dots,c_4$ in one column from each pair is
$\prod b+\prod a>0$, so these rows are a basis, and their minors are a positive multiple of those of $C$. The minor in $P_i$, one column of $P_{i+1}$ and one of
$P_{i+2}$ is $D_i$ times two entries, so $D_i>0$.
\end{proof}

For a $2\times8$ matrix $M$, a pair $P=\{j,j+1\}$ and $u\in\R^2$ put $M_P(u)=u_1M_j+u_2M_{j+1}$. Let $u^s=(u_2,u_1)$. By Lemma~\ref{lem:cell},
\begin{equation}\label{eq:v}
 v_i:=Lc_i=L_{P_{i-1}}(a_i)+L_{P_i}(b_i).
\end{equation}

\begin{lemma}\label{lem:order}
The vectors of $C^\perp$ with support in $A_i$ form a line. It contains a vector $d_i$ with
\begin{equation}\label{eq:w}
 w_i:=Kd_i=D_i\,\kp_{P_{i-1}}(b_{i-1}^s)+D_{i-1}\,\kp_{P_i}(a_{i+1}^s).
\end{equation}
The vectors $d_1,\dots,d_4$ are a basis of $C^\perp$. For all $i<j<i+4$ we have $\det(v_i,v_j)>0$ and $\det(w_i,w_j)>0$. So $z(C)$ and $\zb(C)$ are positive.
\end{lemma}

\begin{proof}
The columns of $C$ in $A_i$ have rank $3$, so the vectors in question form a line. Let $d_i$ have the entries $D_i(b_{i-1,2},-b_{i-1,1})$ on $P_{i-1}$ and
$D_{i-1}(a_{i+1,2},-a_{i+1,1})$ on $P_i$. It is orthogonal to $c_{i-1}$ and $c_{i+1}$, and to $c_{i+2}$, which has no common support. Its product with $c_i$ is
$-D_iD_{i-1}+D_{i-1}D_i=0$. Every $P_i$ begins with an even column, so multiplying column $j$ by $(-1)^j$ gives \eqref{eq:w}. The changed vectors have positive entries
$a_i'=D_ib_{i-1}^s$ and $b_i'=D_{i-1}a_{i+1}^s$ with $\det(b_i',a_{i+1}')=D_{i-1}D_iD_{i+1}>0$. By Lemma~\ref{lem:cell}(ii) they are independent.

For the signs of $\det(v_i,v_j)$ let $j=i+1$ or $j=i+2$ first. The supports lie in the window $P_{i-1},\dots,P_{i+2}$ of eight columns. All products of two different
pairs contribute positive terms, and for $j=i+1$ the common pair $P_i$ contributes $D_i$ times a minor of $L$. Finally
$\det(v_i,v_{i+3})=\det(v_{i+3},v_{i+4})>0$, as $v_{i+4}=-v_i$. For the $w_i$ use $a_i'$, $b_i'$ and $\kp$.
\end{proof}

The combinations $\sum\eta_ic_i$ with $\sum\eta_iv_i=0$ form a plane, and this is $\lb$. In the same way $\lt$ is a plane.

\section{Four lines and two transversals}\label{sec:lines}

\begin{figure}[ht]
\centering
\includegraphics[width=.47\linewidth]{lines.pdf}
\caption{Two points of the cell with the same image are two lines that meet the same four lines $\ell_1,\dots,\ell_4$ in space. The four points on $C$ have the cross-ratio
$z(C)$. The four planes through $C$ and one of the $\ell_i$ have the cross-ratio $\zb(C)$, and they meet $C'$ in its four points. Here $z(C)=2$ and
$z(C')=\frac12$.}\label{fig:lines}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:wall}]
Let $C\in\cS$ and $\Phi(C)=(\lb,\lt)$. A space $C'$ has the same image only if $\lb\subset C'\subset\lt^\perp$. Let $V=\lt^\perp/\lb$, of dimension $4$. Then $C/\lb$ is a
line in the projective space $P(V)$. Let $E_i\subset\R^8$ be the vectors with support in $A_i$.

\emph{The lines $\ell_i$.} We have $E_i\cap\lb=0$, because $C\cap E_i$ is spanned by $c_i$ and $Lc_i=v_i\ne0$. In the same way $E_i\cap\lt=0$. So the restriction
of $\lt$ to the columns outside $A_i$ has rank $2$. These columns are $A_{i+2}$, up to sign, and $i$ is arbitrary. Hence $E_i\cap\lt^\perp$ has dimension $4-2=2$, and its image in $V$ gives a line
$\ell_i$ in $P(V)$. The lines $\ell_i$ depend only on $(\lb,\lt)$.

\emph{Points and planes.} The line $C/\lb$ meets $\ell_i$ in the point $p_i$ of $c_i$. The map $c\mapsto Lc$ identifies $C/\lb$ with $\R^2$. So $z(C)$ is the cross-ratio of
$p_1,\dots,p_4$. The space $V/(C/\lb)=\lt^\perp/C$ is dual to $C^\perp/\lt$, which $d\mapsto Kd$ identifies with $\R^2$. The vector $d_{i+2}$ vanishes on $E_i$. So as a
linear function on $V$ it vanishes on the plane $\pi_i$ through $C/\lb$ and $\ell_i$. The cross-ratio does not change when all indices move by $2$. So $\zb(C)$ is the
cross-ratio of the planes $\pi_1,\dots,\pi_4$ in the pencil of planes through $C/\lb$. By Lemma~\ref{lem:order} the $p_i$ are different, and so are the $\pi_i$. A common
point of $\ell_i$ and $\ell_j$ would lie in $\pi_i\cap\pi_j=C/\lb$ and hence be $p_i=p_j$. So the $\ell_i$ are pairwise skew.

\emph{The second transversal.} Let $C'\in\cS$ be another point with the same image. If the lines $C/\lb$ and $C'/\lb$ had a common point $Q$, then each $\ell_i$ would pass
through $Q$ or lie in the plane of the two lines, and two of the $\ell_i$ would meet. So they are skew. Then every plane through $C/\lb$ meets $C'/\lb$ in one point, and
$\pi_i$ meets it in the point $p_i'$ of $\ell_i$. So $z(C')=\zb(C)$. Exchange $C$ and $C'$ to get $z(C)=\zb(C')$.

If both points were in $S^+$, then $z(C)<\zb(C)=z(C')<\zb(C')=z(C)$, which is impossible. The same holds for $S^-$.
\end{proof}

If more than two points of $\cS$ have the same image, then any two of them exchange $z$ and $\zb$, and all lie on the wall. Section~\ref{sec:exceptions} has an example.

\section{Each half is a ball}\label{sec:shape}

\lead{Slopes and sizes}
Write the vectors on the pair $P_i$ as $b_i=h_i(1,\beta_i)$ and $a_{i+1}=g_{i+1}(1,\alpha_{i+1})$, with indices of $g,h,\alpha,\beta$ modulo $4$. The condition
$D_i>0$ is $\sigma_i:=\alpha_{i+1}-\beta_i>0$. Scaling the rows leaves the ratios $t_i=g_i/h_i$. So $\cS=\Sigma\times\R_{>0}^4$, where $\Sigma$ is the space of slopes
$0<\beta_i<\alpha_{i+1}$ and $t=(t_1,\dots,t_4)$. Let
\[
\begin{aligned}
 F_i&=L_{P_{i-1}}(1,\alpha_i),& G_i&=L_{P_i}(1,\beta_i),\\
 M_i&=\kp_{P_{i-1}}(\beta_{i-1},1),& N_i&=\kp_{P_i}(\alpha_{i+1},1).
\end{aligned}
\]
By \eqref{eq:v} and \eqref{eq:w}, with $D_i=h_ig_{i+1}\sigma_i$, the vectors $v_i$ and $w_i$ are positive multiples of
\begin{equation}\label{eq:tv}
 t_iF_i+G_i\qquad\text{and}\qquad \sigma_iM_i+t_i\sigma_{i-1}N_i .
\end{equation}

\lead{Each size moves the two cross-ratios apart}
Let $(ij)>0$ for $i<j$ and move $u_i$ in the direction of a vector $u$. By the relation $(ab)(cd)-(ac)(bd)+(ad)(bc)=0$ the derivative of $\log\crr(u_1,\dots,u_4)$
is
\begin{equation}\label{eq:der}
 \frac{(u\,u_1)(24)}{(12)(14)},\qquad -\frac{(u\,u_2)(13)}{(12)(23)},\qquad \frac{(u\,u_3)(24)}{(23)(34)},\qquad -\frac{(u\,u_4)(13)}{(14)(34)}
\end{equation}
for $i=1,2,3,4$. When $t_i$ increases, the first vector in \eqref{eq:tv} moves in the direction $F_i$, and $\det(F_i,G_i)>0$. The second moves in the direction
$N_i$, and $\det(N_i,M_i)<0$. So
\[
 f=\log\zb-\log z
\]
strictly decreases in $t_1$ and $t_3$ and strictly increases in $t_2$ and $t_4$, with nonzero derivatives.

\lead{The flow}
Let $s\in\R$ act by $(t_1,t_2,t_3,t_4)\mapsto(e^{-s}t_1,e^{s}t_2,e^{-s}t_3,e^{s}t_4)$. So $\cS=\Sigma\times\R^3\times\R$, with $s$ as the last coordinate and
$\partial f/\partial s>0$. The curves in Figure~\ref{fig:halves} are lines of this flow. Put
\[
\begin{aligned}
 X&=\crr(G_1,F_2,G_3,F_4),& Y&=\crr(M_1,N_2,M_3,N_4),\\
 X'&=\crr(N_1,M_2,N_3,M_4),& Y'&=\crr(F_1,G_2,F_3,G_4).
\end{aligned}
\]
All brackets in these four numbers are positive. For vectors from different pairs this holds as in Lemma~\ref{lem:order}. Two vectors from the same pair give a positive minor times $\sigma_1$ or $\sigma_3$
in $X$ and $X'$, and times $\sigma_2$ or $\sigma_4$ in $Y$ and $Y'$. For $\sigma_4$ note that $P_0$ and $P_4$ are the same pair with opposite signs. The directions
in \eqref{eq:tv} converge at both ends of the flow, so
\begin{equation}\label{eq:ends}
 f\to\log(Y/X)\ \ (s\to+\infty),\qquad f\to\log(X'/Y')\ \ (s\to-\infty).
\end{equation}
Hence the line over a point of $\Sigma\times\R^3$ meets $S^+$ exactly when $X<Y$, and then in an interval that is unbounded above. It meets $S^-$ exactly when $X'<Y'$, and it meets the wall
exactly when both inequalities hold, in one point.

\lead{The slopes}
$X$ and $X'$ depend only on the slopes on $P_1$ and $P_3$, and $Y$ and $Y'$ only on those on $P_2$ and $P_4$. When $\alpha_2$ increases, $F_2$ moves in the direction of the second
column of $P_1$ and $N_1$ in the direction of the first. By \eqref{eq:der} both $X$ and $X'$ strictly increase. They tend to $0$ for $\alpha_2\to\beta_1$. Let
$\Sigma_+,\Sigma_-\subset\Sigma$ be the sets $X<Y$ and $X'<Y'$, and $\Sigma_0=\Sigma_+\cap\Sigma_-$. The other seven slopes form an open convex set, which is
diffeomorphic to $\R^7$. For each choice of them, each of the three sets is an interval $\beta_1<\alpha_2<h$ with $\beta_1<h\le\infty$.

\begin{lemma}\label{lem:tube}
Let $U\subset\R^m\times\R$ be open and meet every line $\{p\}\times\R$ in a nonempty interval. Then $U$ is diffeomorphic to $\R^{m+1}$.
\end{lemma}

\begin{proof}
A partition of unity gives a smooth function $g$ on $\R^m$ with $(p,g(p))\in U$, because the intervals are convex. Choose a smooth function $\rho\ge1$ on $U$ that is at least the
inverse of the distance to the complement of $U$. The map $(p,r)\mapsto\bigl(p,\int_{g(p)}^r\rho(p,r')\,dr'\bigr)$ is smooth and has a positive derivative in $r$, so it is one-to-one. It is onto $\R^m\times\R$,
because the integral diverges at both ends of every interval. At a finite end $e$ this holds because the distance from $(p,r')$ to the complement is at most $|r'-e|$. The ends need not depend
continuously on $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shape}]
By Lemma~\ref{lem:tube} the sets $\Sigma_+$, $\Sigma_-$ and $\Sigma_0$ are diffeomorphic to $\R^8$. The half $S^+$ is open in $\Sigma_+\times\R^3\times\R$ and meets every
line in a nonempty interval. So it is diffeomorphic to $\R^{12}$. The same holds for $S^-$ over $\Sigma_-$. The wall is the graph of a function on
$\Sigma_0\times\R^3$, which is smooth because $\partial f/\partial s\ne0$.

A vector $\eta L$ of the row space of $L$ that is orthogonal to $C$ satisfies $\eta v_i=0$ for all $i$, so $\eta=0$. Hence $\lt$, which lies in $C^\perp$, meets the row space of $L$ only in $0$, and the pairing of $L^\perp$ with
$\lt$ has rank $2$. So the four equations $\lb\lt^\T=0$ are independent already in $\lb$. Near the image of a point of $\cS$ the pairs $(\lb,\lt)$ form a manifold
of dimension $8+8-4=12$. On each half $\Phi$ is continuous and one-to-one, and invariance of domain gives the last statement.
\end{proof}

\section{Quadruple cuts}\label{sec:cuts}

Let $\mathcal N$ be the set of pairs $(\lb,\lt)$ that satisfy the conditions for $\cM$, except that nothing is asked of the $X_{ij}$. The image of $\cS$ lies in $\mathcal N$
\cite[Proposition~3.1]{Gal}. For $\eta\in\R^2$ and a $2\times2$ matrix $x$ let $\ang{\eta|x}$ be the contraction of the first index, so that
$\ang{\eta|\lb_j\lt_j^\T}=\ang{\eta\lb_j}\lt_j$. Let $q$ be a quadruple cut and write
\[
 q-x_{2i}=\mu_i\mt_i^\T\quad(i=1,\dots,4),\qquad \mu_{i+4}=-\mu_i,\ \mt_{i+4}=-\mt_i .
\]
For $j=2i$ we get
\begin{equation}\label{eq:one}
 x_{j+2}-x_j=\mu_i\mt_i^\T-\mu_{i+1}\mt_{i+1}^\T=\lb_j\lt_j^\T+\lb_{j+1}\lt_{j+1}^\T .
\end{equation}
The determinant is $-\ang{\mu_i\mu_{i+1}}\sq{\mt_i\mt_{i+1}}=X_{j,j+2}=\ang{j\,j{+}1}\sq{j\,j{+}1}>0$. More generally
\begin{equation}\label{eq:X}
 X_{2i,2l}=-\ang{\mu_i\mu_l}\sq{\mt_i\mt_l}.
\end{equation}
Let $C(q)$ be the set of all vectors with the entries $\ang{\eta_i\lb_j}$ for $j\in P_i$, where $\eta_1,\dots,\eta_4\in\R^2$ and
$\eta_i-\eta_{i-1}\in\R\mu_i$ for all $i$ modulo $4$.

\begin{proposition}\label{prop:plane}
Let $(\lb,\lt)\in\mathcal N$.
\begin{enumerate}
\item For every quadruple cut $q$ the space $C(q)$ has dimension $4$, satisfies $\lb\subset C(q)\subset\lt^\perp$ and contains a nonzero vector with support in each
$A_i$.
\item Every $C\in\cS$ with image $(\lb,\lt)$ is $C(q)$ for exactly one quadruple cut $q$, and then $z(C)=\crr(\mu_1,\dots,\mu_4)$ and
$\zb(C)=\crr(\mt_1,\dots,\mt_4)$.
\item The sign of $\mathcal D(q)$ is that of $\crr(\mt_1,\dots,\mt_4)-\crr(\mu_1,\dots,\mu_4)$. If it is not $0$, there is at most one other quadruple cut,
and it has the opposite sign.
\item $C(q)\in\cS$ if and only if the signs of the pairs $(\mu_i,\mt_i)$ can be chosen such that for every $i$ and $j=2i$ the vectors
$\mu_i,\lb_j,\lb_{j+1},\mu_{i+1}$ follow each other counterclockwise within less than half a turn.
\end{enumerate}
\end{proposition}

The condition in (iv) says that the brackets $\ang{\mu_i\lb_j}$, $\ang{\mu_i\lb_{j+1}}$, $\ang{\lb_j\mu_{i+1}}$, $\ang{\lb_{j+1}\mu_{i+1}}$ and $\ang{\mu_i\mu_{i+1}}$ are positive.

\begin{proof}
(i) Neighboring $\mu_i$ are independent by \eqref{eq:one}. So $\sum\tau_i\mu_i=0$ has a plane of solutions $\tau$, and with $\eta_4$ this gives dimension $4$, as the entries on $P_i$ determine $\eta_i$. Equal
$\eta_i$ give $\lb$. The product of a vector of $C(q)$ with $\lt$ is
\[
 \sum_i\ang{\eta_i|(x_{2i+2}-x_{2i})}=\sum_i\ang{\eta_i-\eta_{i-1}|(q-x_{2i})}=0 .
\]
The vector with
\begin{equation}\label{eq:row}
 \eta_{i-1}=\ang{\mu_{i+1}\mu_i}\,\mu_{i-1},\qquad \eta_i=\ang{\mu_{i-1}\mu_i}\,\mu_{i+1}
\end{equation}
and the other two $\eta$ equal to $0$ has support in $A_i$.

(ii) Let $C\in\cS$ with the basis $c_1,\dots,c_4$. For $\eta\in\R^2$ write the vector with the entries $\ang{\eta\lb_j}$ as $\sum t_i(\eta)c_i$. The four numbers $t_i(\eta)$
are the coefficients of a relation $\sum t_i(\eta)v_i=0$, and all relations between the $v_i$ arise in this way. Three of the $v_i$ have only a line of relations, so no
$t_i$ is identically zero. Let $\mu_i$ span the kernel of $t_i$. On $P_i$ only $c_i$ and $c_{i+1}$ are not zero. So $c_{i+1}$ on $P_i$ and
$c_{i-1}$ on $P_{i-1}$ are multiples of $\ang{\mu_i\lb_j}$. Hence $c_i$ has the form above with $\eta_{i-1}\in\R\mu_{i-1}$, $\eta_i\in\R\mu_{i+1}$ and
$t_i(\eta_{i-1})=t_i(\eta_i)=1$, so $\eta_i-\eta_{i-1}\in\R\mu_i$. As the $t_i$ describe the relations between the $v_i$, the minors of $(v_1,\dots,v_4)$ are
proportional to the complementary minors of $(t_1,\dots,t_4)$, up to the usual signs, and $z(C)=\crr(\mu_1,\dots,\mu_4)$. In particular the $\mu_i$ are pairwise independent. Let $q$ be the
point with $\ang{\mu_1|(q-x_2)}=0$ and $\ang{\mu_2|(q-x_4)}=0$. As $c_2$ is orthogonal to $\lt$, $\ang{\eta_1|(x_4-x_2)}+\ang{\eta_2|(x_6-x_4)}=0$. With
$\ang{\eta_2-\eta_1|(q-x_4)}=0$ this gives $\ang{\eta_2|(x_6-q)}=\ang{\eta_1|(x_2-q)}=0$. So $\ang{\mu_3|(q-x_6)}=0$, and $c_3$ gives
$\ang{\mu_4|(q-x_8)}=0$ in the same way. So $q$ is a quadruple cut with $C(q)=C$. It is the only one, because $C$ determines the $c_i$, these determine the $\mu_i$ up to factors, and these determine $q$. The same
construction with $\lt$ and $\mt_i$ gives $C(q)^\perp$, because the product of two such vectors is
$\sum_i\bigl(\ang{\eta_i\mu_i}\sq{\tilde\eta_i\mt_i}-\ang{\eta_{i-1}\mu_i}\sq{\tilde\eta_{i-1}\mt_i}\bigr)=0$. So $\zb(C)=\crr(\mt_1,\dots,\mt_4)$.

(iii) In the coordinates of \cite{FGLS}, $\mathcal D(q)$ is a positive multiple of the determinant of the four matrices $\mu_i\mt_i^\T$ as vectors in $\R^4$. This is
\[
 \ang{\mu_1\mu_4}\ang{\mu_2\mu_3}\sq{\mt_1\mt_2}\sq{\mt_3\mt_4}-\ang{\mu_1\mu_2}\ang{\mu_3\mu_4}\sq{\mt_1\mt_4}\sq{\mt_2\mt_3}
 =X_{46}X_{28}\,\bigl(\crr(\mt)-\crr(\mu)\bigr)
\]
by \eqref{eq:X}, and $X_{46}X_{28}>0$. If it is not zero, then $x_2,x_4,x_6,x_8$ span an affine space $H$ of dimension $3$ that does not contain $q$. The differences of
the four equations for a quadruple cut are linear and independent. So all quadruple cuts lie on the line through $q$ normal to $H$, for the bilinear form of $(x)^2$. On this line the equation
$(q'-x_2)^2=0$ is a polynomial of degree at most two with a simple zero at $q$. The other zero, if there is one, is the reflection of $q$ in $H$. The affine function
$\mathcal D$ vanishes on $H$, so it has the opposite sign there.

(iv) Assume the condition, and let $c_i$ be the negative of the vector in \eqref{eq:row}. Its entries on $P_{i-1}$ are
$\ang{\mu_i\mu_{i+1}}\ang{\mu_{i-1}\lb_j}>0$, and on $P_i$ they are $\ang{\mu_{i-1}\mu_i}\ang{\lb_j\mu_{i+1}}>0$. The number $D_i$ is a positive multiple of
$\ang{\mu_i\mu_{i+1}}\ang{2i\;2i{+}1}$. By Lemma~\ref{lem:cell}(ii) $C(q)\in\cS$. Conversely let $C(q)\in\cS$. By the proof of (ii), $a_{i+1}=\delta_i\,(\ang{\mu_i\lb_j})_{j\in P_i}$ and
$b_i=\gamma_i\,(\ang{\lb_j\mu_{i+1}})_{j\in P_i}$ with real $\delta_i,\gamma_i\ne0$. Choose the signs of the $\mu_i$ such that all $\delta_i$ are positive. By the relation for
$2\times2$ determinants, $D_i=\gamma_i\delta_i\ang{\mu_i\mu_{i+1}}\ang{2i\;2i{+}1}$, so $\gamma_i\ang{\mu_i\mu_{i+1}}>0$. The row $c_i$ has
$\eta_{i-1}=\delta_{i-1}\mu_{i-1}$ and $\eta_i=-\gamma_i\mu_{i+1}$. As $\eta_i-\eta_{i-1}\in\R\mu_i$, we get
$\delta_{i-1}\ang{\mu_{i-1}\mu_i}=\gamma_i\ang{\mu_i\mu_{i+1}}>0$. So all $\ang{\mu_i\mu_{i+1}}$ and all $\gamma_i$ are positive, and the entries of $a_{i+1}$ and $b_i$ give the
other four brackets.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mandelstam}]
The first formula follows from \eqref{eq:X} and Proposition~\ref{prop:plane}(ii). The second does as well, because $(13)(24)=(12)(34)+(23)(14)$ gives
$1+\crr=(13)(24)/\bigl((23)(14)\bigr)$.
\end{proof}

\section{Vertices}\label{sec:vertex}

\lead{The test}
Let $(\lb,\lt)\in\cM$. For a point $y$ put $r_j=\ang{\lb_j|(y-x_j)}=\ang{\lb_j|(y-x_{j+1})}$, so $r_{j+8}=-r_j$ and
\begin{equation}\label{eq:rstep}
 \det(r_j,r_{j+1})=\ang{j\,j{+}1}\,(y-x_{j+1})^2 .
\end{equation}
The region $\Delta(x)$ of \cite{FGLS} consists of points $y$ with $(y-x_j)^2\ge0$ for all $j$ for which each of the eight sequences
\[
 \det(r_i,r_{i+1}),\ \det(r_i,r_{i+2}),\ \dots,\ \det(r_i,r_{i+7})\qquad(i=1,\dots,8)
\]
changes its sign $k=4$ times. (In \cite{FGLS} the entries are $\ang{ij}(y-\ell^*_{ij})^2$, where $\ell^*_{ij}$ is the point with $\ang{\lb_i|(\ell^*_{ij}-x_i)}=0$ and
$\ang{\lb_j|(\ell^*_{ij}-x_j)}=0$. For $\ang{ij}\ne0$ this is the same number. For parallel $\lb_i,\lb_j$ we use the determinant, which is a polynomial.) A quadruple cut $q$ is called a \emph{vertex} of $\Delta(x)$ if $(q-x_j)^2\ge0$ for all $j$, and if the zeros in the
eight sequences for $y=q$ can be replaced by signs such that each sequence changes its sign four times \cite[Section~5.1]{FGLS}, \cite[Section~7.4.1]{Sta}.

\begin{lemma}\label{lem:turn}
Let $(\lb,\lt)\in\cM$ and let $q$ be a quadruple cut with $(q-x_j)^2>0$ for $j=1,3,5,7$. Then
\begin{equation}\label{eq:r}
 r_{2i-1}=\ang{\lb_{2i-1}\mu_i}\mt_i,\qquad r_{2i}=\ang{\lb_{2i}\mu_i}\mt_i ,
\end{equation}
these vectors are not zero, and only these four pairs are parallel. The point $q$ is a vertex if and only if the vectors $r_j$ turn by $5\pi$ in eight steps. Here a step inside a
parallel pair counts $0$ or $\pi$, for equal and for opposite directions, and every other step counts its angle in $(0,\pi)$.
\end{lemma}

\begin{proof}
Equation \eqref{eq:r} is the definition of $r_j$ at $y=q$. By \eqref{eq:rstep} the determinants $\det(r_{2i},r_{2i+1})$ are positive, and every $r_j$ occurs in one of
them. The $\mt_i$ are pairwise independent by \eqref{eq:X}, because all $X_{2i,2l}$ are positive. So the only zeros are $\det(r_{2i-1},r_{2i})$. The sequence for $r_{2i-1}$ begins with this
zero and ends with $\det(r_{2i-1},r_{2i+6})=\det(r_{2i-2},r_{2i-1})>0$. If it changes its sign four times, then the zero was replaced by a positive sign. The sequence for $r_{2i}$ begins with a positive number and ends with this zero, and the same holds. So only positive signs have to be
considered. With them a sequence changes its sign exactly when the turning passes a multiple of $\pi$. A zero at the beginning or at the end lies just inside the first or the last interval between two multiples. As
$r_9=-r_1$, the turning in eight steps is $m\pi$ with $m$ odd, and each sequence has $m-1$ changes.
\end{proof}

\lead{Turning of the spinors}
The changes of sign in the definition of $\cM$ say that the $\lb_j$ turn by $3\pi$ and the $\lt_j$ by $5\pi$ in eight steps, with every step in $(0,\pi)$. Put $\nu_j=(-1)^j\lt_j$. These vectors turn clockwise,
with steps in $(0,\pi)$ and in total by $8\pi-5\pi=3\pi$. Contract \eqref{eq:one} with $\lb_{j+1}$ and with $\lb_j$, for $j=2i$, to get
\begin{equation}\label{eq:cone}
\begin{aligned}
 \ang{j\,j{+}1}\,\nu_j&=\ang{\mu_i\lb_{j+1}}\,\mt_i+\ang{\lb_{j+1}\mu_{i+1}}\,\mt_{i+1},\\
 \ang{j\,j{+}1}\,\nu_{j+1}&=\ang{\mu_i\lb_j}\,\mt_i+\ang{\lb_j\mu_{i+1}}\,\mt_{i+1}.
\end{aligned}
\end{equation}
The determinant of $q-x_{j+1}=\mu_i\mt_i^\T-\lb_j\lt_j^\T$ is $-\ang{\mu_i\lb_j}\sq{\mt_i\lt_j}$. With \eqref{eq:cone} this is
\begin{equation}\label{eq:odd}
 (q-x_{2i+1})^2=-\frac{\ang{\mu_i\lb_{2i}}\ang{\lb_{2i+1}\mu_{i+1}}}{\ang{2i\;2i{+}1}}\,\sq{\mt_i\mt_{i+1}} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cut}(i)]
Let $C\in S^+$ have the image $(\lb,\lt)$, and let $q$ be the quadruple cut with $C=C(q)$. By Proposition~\ref{prop:plane}(ii) and (iii) $\mathcal D(q)>0$, so $q=q^+$. Choose signs as in part (iv) of the proposition. By \eqref{eq:one}
$\sq{\mt_i\mt_{i+1}}<0$, and by \eqref{eq:odd} $(q-x_j)^2>0$ for odd $j$. So Lemma~\ref{lem:turn} applies. Let $\varphi_i\in(0,\pi)$ be the clockwise angle from $\mt_i$ to $\mt_{i+1}$. By \eqref{eq:cone}
$\nu_{2i}$ and $\nu_{2i+1}$ lie in the open cone between $\mt_i$ and $\mt_{i+1}$. The two clockwise steps from $\nu_{2i-1}$ over $\mt_i$ to $\nu_{2i}$ are less than $\pi$ each, and the step from
$\nu_{2i-1}$ to $\nu_{2i}$ is less than $\pi$, so it is their sum. Hence the $\mt_i$ turn together with the $\nu_j$, and $\sum\varphi_i=3\pi$. By \eqref{eq:r} the vector $r_{2i-1}$ is a positive multiple
of $\mt_i$ and $r_{2i}$ a negative one. So each parallel pair counts $\pi$, and the step from $r_{2i}$ to $r_{2i+1}$ counts $\pi-\varphi_i$. The sum is $8\pi-3\pi=5\pi$, and $q$ is a vertex. The proof for $S^-$ is the same.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cut}(ii)]
Let $q$ be a vertex with $(q-x_j)^2\ne0$, and so $>0$, for $j=1,3,5,7$. By Lemma~\ref{lem:turn} the $r_j$ turn by $5\pi$.

\emph{Every parallel pair has opposite directions.} Consider the first pair and the points $y_s=x_2+s(q-x_2)$ for $0<s\le1$. As $(q-x_2)^2=0$,
\[
 (y_s-x_j)^2=(1-s)(x_2-x_j)^2+s\,(q-x_j)^2 .
\]
For $s<1$ this is positive if $j\ne2$. For $j=1,3$ the second term is positive, and for the other $j$ the first. So for $0<s<1$ the $r_j$ still turn by $5\pi$, and the directions of $r_1$ and $r_2$ do not change. Let $s\to0$.
The vectors $r_3,\dots,r_8$ converge to their values at $y=x_2$. There $\ang{12}\det(r_3,r_j)$ is the bracket $\ang{1\,2\,3\,j}$ of the momentum twistors $(\lb_j,\ang{\lb_j|x_j})$. By \cite[Theorem~8.3]{Gal} the
brackets $\ang{1234},\dots,\ang{1238}$ change their sign $k-2=2$ times, and the last one is not zero. So $r_3,\dots,r_8$ turn by less than $3\pi$ at $x_2$. The steps from $r_2$ to $r_3$ and from $r_8$ to
$r_9$ count at most $\pi$ each. If the pair $r_1,r_2$ counted $0$, the total would be less than $5\pi$. So it counts $\pi$. The set $\cM$ is invariant under rotation of the columns, with rotated external data, so the same holds for the other
three pairs.

\emph{Signs.} By \eqref{eq:r} we can now choose the signs with $\ang{\lb_{2i-1}\mu_i}>0$ and $\ang{\mu_i\lb_{2i}}>0$ for all $i$. By \eqref{eq:odd} $\sq{\mt_i\mt_{i+1}}<0$, and by \eqref{eq:one}
$\ang{\mu_i\mu_{i+1}}>0$. For $j=2i$ the relation
\[
 \ang{\mu_i\lb_{j+1}}\ang{\lb_j\mu_{i+1}}=\ang{\mu_i\lb_j}\ang{\lb_{j+1}\mu_{i+1}}+\ang{\mu_i\mu_{i+1}}\ang{j\,j{+}1}
\]
has a positive right side. So the two brackets on the left have the same sign. Call $i$ \emph{bad} if both are negative. If no $i$ is bad, then all brackets in Proposition~\ref{prop:plane}(iv) are positive.

\emph{No $i$ is bad.} Let $\varphi_i$ be as before. As in the proof of (i) the $r_j$ turn by $8\pi-\sum\varphi_i$, so $\sum\varphi_i=3\pi$. By \eqref{eq:cone} the clockwise angles from $\mt_i$ to $\nu_{2i}$ and from $\nu_{2i+1}$
to $\mt_{i+1}$ are in $(0,\pi)$ in both cases. So the path $\mt_i,\nu_{2i},\nu_{2i+1},\mt_{i+1}$ turns clockwise by an angle in $(0,3\pi)$ that equals $\varphi_i$ up to a multiple of $2\pi$. If $i$ is not bad, both $\nu$ lie in the
cone, and the angle is $\varphi_i$. If $i$ is bad, then $\sq{\mt_i\nu_{2i+1}}>0$ by \eqref{eq:cone}. So the path has passed $\pi$ before its last step, and the angle is $\varphi_i+2\pi$. The path
$\nu_{2i-1},\mt_i,\nu_{2i}$ turns as much as the single step, as before. So the $\nu_j$ turn by $3\pi$ plus $2\pi$ for every bad $i$. They turn by $3\pi$, so no $i$ is bad.

By Proposition~\ref{prop:plane}, $C(q)\in\cS$, $\lb\subset C(q)\subset\lt^\perp$, and $z<\zb$ if $\mathcal D(q)>0$. As $\lb\subset L^\perp$ and $\lt\subset K^\perp$ are planes, $\Phi(C(q))=(\lb,\lt)$.
\end{proof}

\section{Overlap and exceptions}\label{sec:exceptions}

\lead{The overlap}
The example in Section~\ref{sec:results} has an image in $\cM$ that comes from both halves. Off the wall the two quadruple cuts are simple solutions of their equations, so all conditions persist for nearby points. So the images
of the halves have an open set in common. They are not equal. Exact examples show points of $\cM$ that come from $S^+$ only, and others that come from $S^-$ only.

\lead{A fifth null-separated point}
Theorem~\ref{thm:cut}(ii) assumes that $q$ is not null-separated from $x_1,x_3,x_5,x_7$, and this is necessary. Let one entry of one $b_i$ tend to $0$ while $D_i>0$. The point $C$ tends to a boundary point of the cell, and its quadruple cut
becomes null-separated from a fifth dual point. The test is closed under limits, because finitely many choices of signs are possible. So the limit still passes it if its image is in $\cM$, but its space $C(q)$ is on the boundary of $\cS$. There are exact
examples off the wall.

\begin{figure}[ht]
\centering
\includegraphics[width=.33\linewidth]{fan.pdf}
\caption{The four spinors $\mu_i$ of the quadruple cut $q_0$ and the directions of the $\lb_j$. The spinors of $q_\theta$ are turned by $\theta$ together. The space $C(q_\theta)$ lies in the cell while they stay in the shaded
sectors, that is for $\abs\theta<\arctan\frac19\approx6.34^\circ$, with $\theta$ modulo $\pi$.}\label{fig:fan}
\end{figure}

\lead{A circle of quadruple cuts}
When the wall is approached, the two quadruple cuts meet at a double root, if $x_4-x_2$, $x_6-x_2$, $x_8-x_2$ stay independent and the normal of their span does not become null. On the wall itself more can happen. Let
\[
\renewcommand{\arraystretch}{1.12}
\begin{array}{r|rrrrrrrr}
 j&2&3&4&5&6&7&8&9\\\hline
 \lb_j&(4,1)&(-4,5)&(-5,4)&(-1,-4)&(1,-4)&(5,4)&(4,5)&(-4,1)\\
 48\cdot5\,\lt_j&(45,-5)&(15,25)&(-25,-15)&(5,-45)&(5,45)&(-25,15)&(15,-25)&(45,5)
\end{array}
\]
and choose the origin such that $x_2=\begin{psmallmatrix}-1&0\\0&0\end{psmallmatrix}$. This pair satisfies all conditions for $\cM$, for example with the external data
\[
\setlength{\arraycolsep}{4pt}
 L=\begin{pmatrix}56&33&33&3&0&-11&-22&-22\\1&11&22&14&33&33&22&0\end{pmatrix},\qquad
 \kp=\begin{pmatrix}9&15&24&4&3&-3&-11&-21\\0&9&30&7&12&12&7&3\end{pmatrix}.
\]
One finds
\[
 x_4=\tfrac12\begin{pmatrix}-1&-1\\1&1\end{pmatrix},\qquad x_6=\begin{pmatrix}0&0\\0&1\end{pmatrix},\qquad x_8=\tfrac12\begin{pmatrix}-1&1\\-1&1\end{pmatrix}.
\]
For every angle $\theta$ the point
\[
 q_\theta=\tfrac12\begin{pmatrix}\cos2\theta-1&\sin2\theta\\ \sin2\theta&1-\cos2\theta\end{pmatrix}
\]
is a quadruple cut, with $\mu_1=(\cos\theta,\sin\theta)$ and $\mu_2,\mu_3,\mu_4$ turned from it by $135^\circ$, $270^\circ$ and $405^\circ$. So these quadruple cuts form a circle, and $\mathcal D=0$ on it, because $x_2,x_4,x_6,x_8$ lie in a plane.
By Proposition~\ref{prop:plane}(iv) $C(q_\theta)$ lies in the cell exactly when each $\mu_i$ is between $\lb_{2i-1}$ and $\lb_{2i}$ (Figure~\ref{fig:fan}), that is for $\abs{\tan\theta}<\frac19$. So a whole arc of points on the
wall has the same image. The rest of the circle consists of quadruple cuts that do not come from the cell.

\section{The boundary of a half}\label{sec:boundary}

A \emph{positive geometry} \cite{ABL} is a region in a projective variety with a rational form that is fixed by its residues: on every boundary component the residue is again
the form of a positive geometry, down to points. The closure of a positroid cell such as $\cS$ is one. For generic external data the halves are not.

\lead{Thirteen facets}
A \emph{facet} is a cell of dimension $11$ in the closure of $\cS$. There are $16$, four of each kind for $i=1,\dots,4$:
\begin{enumerate}
\item[(a)] $b_i$ has the entry $0$ in column $2i+1$, or (b) $a_{i+1}$ has the entry $0$ in column $2i$;
\item[(c)] $D_i=0$, that is columns $2i$ and $2i+1$ of $C$ are parallel;
\item[(d)] $C$ contains a vector with support in $P_i$, that is columns $2i$ and $2i+1$ of $C^\perp$ are parallel.
\end{enumerate}

\begin{proposition}\label{prop:facets}
The wall divides each of the eight facets (a) and (b) into two parts diffeomorphic to $\R^{11}$, one on the boundary of each half. The facets (c) belong to the boundary of $S^-$ only
for $i=1,3$ and of $S^+$ only for $i=2,4$. The facets (d) belong to the boundary of $S^+$ only for $i=1,3$ and of $S^-$ only for $i=2,4$.
\end{proposition}

So each half has $8+4$ of these facets, and the wall is the thirteenth.

\begin{proof}
On all $16$ facets the vectors of $C$, and those of $C^\perp$, with support in $A_i$ still form a line, because the columns of $C$ outside $A_i$ and those in $A_i$ have rank $3$. So the directions of $v_i$ and
$w_i$ are continuous there.

(a), (b) The proof of Lemma~\ref{lem:order} needs only that the vectors $a_i,b_i$ are nonzero with entries $\ge0$ and that $D_i>0$. So $z$ and $\zb$ are positive. For $\alpha_{i+1}=\infty$ we measure the size of
$a_{i+1}$ by the sum of its entries. Then the flow of Section~\ref{sec:shape} and its limits stay as they are. If $\alpha_2$ is not the slope at its end, the argument with $\alpha_2$ works with one slope less.
Otherwise use $\alpha_4$, since a shift of the indices by $2$ changes neither cross-ratio.

(c) Only the bracket $(w_iw_{i+1})$ vanishes, and all others stay positive. It is in the numerator of $\zb$ for $i=1,3$ and in the denominator for $i=2,4$. So $\zb$ tends to $0$ or to $\infty$, while $z$ stays finite and positive. (d) The
passage to $C^\perp$, with the signs $(-1)^j$, exchanges $L$ and $\kp$, $z$ and $\zb$, and (c) and (d).
\end{proof}

On the facets (c) and (d) one pair of neighboring spinors becomes proportional, and $X_{2i,2i+2}=0$. On (a) and (b) the quadruple cut becomes null-separated from a fifth dual point, as described above.

\lead{An elliptic curve}
Follow the wall down to the faces of smaller dimension. On one face of dimension $2$, or on its rotation, it is an arc of a plane cubic (Figure~\ref{fig:face}).

\begin{figure}[ht]
\centering
\includegraphics[width=.36\linewidth]{face.pdf}
\caption{The face $T$ for the external data with the columns $(1,3^j)^\T$ of $L$ and $(1,j)^\T$ of $\kp$. The wall is an arc of a smooth cubic, which continues outside the
triangle.}\label{fig:face}
\end{figure}

\begin{theorem}\label{thm:genus}
For all external data $(L,\kp)$ outside a proper algebraic subset, the closures of $S^+$ and $S^-$ are not positive geometries in the sense of \cite{ABL}.
\end{theorem}

\begin{proof}
\emph{The face.} Let $T$ be the cell of all $C=\ang{e_1,\,ue_2+re_3+se_4,\,e_5,\,e_7}$ with $u,r,s>0$. Its Zariski closure is a projective plane. If $b_1,b_3,b_4$ tend to $0$ and all slopes except
$\alpha_2$ tend to their ends $0$ and $\infty$, the vectors \eqref{eq:v} and \eqref{eq:w} become, up to positive factors,
\[
 v=(L_1,\ uL_2+rL_3+sL_4,\ L_5,\ L_7),\qquad w=(r\kp_2+u\kp_3,\ s\kp_3+r\kp_4,\ \kp_6,\ \kp_8).
\]
All brackets are positive. The bracket $(w_1w_2)$ is $r$ times a linear form with positive coefficients, and the other brackets that are not constant are linear. So $z=\zb$ is a cubic equation in $u,r,s$.

\emph{The wall crosses $T$ or its neighbor.} For $r\to0$ we have $\zb\to0$, and $z$ stays positive. So $T$ has points with $z>\zb$. In the corner $\ang{e_1,e_3,e_5,e_7}$ the numbers are $\crr(L_1,L_3,L_5,L_7)$
and $\crr(\kp_2,\kp_4,\kp_6,\kp_8)$. If the first is smaller, then $T$ also has points with $z<\zb$. If it is larger, shift all indices by one pair. This fixes the corner and replaces $z$ and $\zb$ by their
inverses, so the shifted face has points of both kinds. We exclude equality.

\emph{The curve.} The discriminant of the cubic is a polynomial in the entries of $L$ and $\kp$. It is not zero for the data of Figure~\ref{fig:face}, and by the shift the same holds for the other face. So
for generic data both cubics are smooth, hence irreducible and of genus $1$. The common boundary of the two parts of the crossed face contains an arc, and the cubic is the Zariski closure of this arc.

\emph{The way down.} Move the seven slopes to their ends one after another, and then $b_1,b_3,b_4$ to $0$. This gives cells $\cS=S_{12},S_{11},\dots,S_2=T$, each a facet of the one before. Let $S_d^\pm$ be the
parts of $S_d$ with $z<\zb$ and with $z>\zb$. We show that the closure of $S_{d-1}^\pm$ is a boundary component of the closure of $S_d^\pm$. At the points of $S_{d-1}$ with $d-1\ge5$ the cross-ratios are continuous on the
closure of $\cS$, as in Proposition~\ref{prop:facets}. The closure of $S_5$ consists of sums of a plane in $\ang{e_1,\dots,e_4}$ and two lines in $\ang{e_5,e_6}$ and $\ang{e_7,e_8}$. On $S_5,\dots,S_2$ the lines with support in
$\{1,2\}$, $\{2,3,4\}$, $\{5,6\}$ and $\{7,8\}$ are unique. They are spanned by $e_1+B_1e_2$, $ue_2+re_3+se_4$, $e_5+B_3e_6$ and $e_7+B_4e_8$ with $B_i\ge0$ and $u+r+s=1$, and
\[
 w=(B_1r\kp_1+r\kp_2+u\kp_3,\ s\kp_3+r\kp_4,\ B_3\kp_5+\kp_6,\ B_4\kp_7+\kp_8)
\]
up to positive factors. So the cross-ratios are continuous on the closure of $S_5$ at the points of these cells. Near $T$ they are continuous in the seven slopes (or their inverses), the $B_i$ and $u,r,s$ together, so all parts $S_d^\pm$ are nonempty. Hence the
closure of $S_d^+$ contains $S_{d-1}^+$ and no point of $S_{d-1}^-$, and the other way round. The rest of $S_{d-1}$ lies on the wall and has smaller dimension. In each step one entry of one row tends to $0$. By the list of minors in
Section~\ref{sec:coordinates}, a minor that vanishes on $S_{d-1}$ and not on $S_d$ is linear in this entry with a nonzero coefficient. If the entry continues through $0$, the point stays in the real Zariski closure of $S_d$ and this minor changes its sign. So the points of $S_{d-1}$
are boundary points. This is the definition of a boundary component in \cite[Appendix~A.1]{ABL}.

After ten steps we arrive at the two parts of $T$. The cubic is a boundary component of both. But a one-dimensional positive geometry has genus $0$ \cite[Sections~2.4 and~5.3]{ABL}. The same argument applies to the shifted face.
\end{proof}

The cell $\cS$ itself has a canonical form. So it is the cut that leaves the class of positive geometries.

\lead{Positive distances}
Galashin calls an open set of external data immanant-positive. It is not empty, and it contains the pair of \cite[(2.33)]{DFLP}, where $\Lambda^\perp$ and $\tilde\Lambda$ have the columns
$(1,j)^\T$ and $(1,j,\dots,j^5)^\T$ \cite[Corollary~6.16, Remark~6.17]{Gal}. For all data in this set the $X_{ij}$ with $j\ne i,i\pm1$ are positive on the whole
cell $\cS$ \cite[Corollary~6.21, Lemma~6.24]{Gal}, because the numbers $\rho_{ij}$ of \cite[Definition~6.23]{Gal} are at least $2$ for this cell. Then $\Phi(\cS)\subset\cM$, and the part of a half with image in $\cM$ is the whole half, a ball. For other data some $X_{ij}$ can be negative on a part of the cell, and we do not know whether the rest of each half is
connected.

\section{The ordinary amplituhedron}\label{sec:k2}

The four-mass cell for the amplituhedron with $k=2$, $m=4$ and $n=8$ behaves in the same way, and here the wall is easier to see. Let $Z$ be a $6\times8$ matrix with positive maximal minors, and
$K$ a $2\times8$ matrix with row space $\ker Z$ whose columns become those of a matrix $\kp$ with positive $2\times2$ minors after multiplication of column $j$ by $(-1)^j$. The cell consists of all $C\in\Gr(2,8)$ that have a
matrix with the columns
\[
 a_1p_1,\ b_1p_1,\ a_2p_2,\ b_2p_2,\ a_3p_3,\ b_3p_3,\ a_4p_4,\ b_4p_4,\qquad a_i,b_i>0,\quad \det(p_i,p_j)>0\ (i<j),
\]
and it is mapped by $C\mapsto CZ^\T$ to $\Gr(2,6)$. Let $K_j$ be the columns of $K$, and
\[
 z(C)=\crr(p_1,\dots,p_4),\qquad \zb(C)=\crr(\omega_1,\dots,\omega_4),\qquad \omega_i=a_iK_{2i}-b_iK_{2i-1}.
\]

\begin{proposition}\label{prop:k2}
Theorem~\ref{thm:wall} holds for this cell and this map. The two halves are diffeomorphic to $\R^8$ and the wall to $\R^7$, for every $Z$.
\end{proposition}

\begin{proof}
A plane $C'$ with $C'Z^\T=CZ^\T$ lies in the $4$-space $V=C\oplus\ker Z$. Let $\ell_i$ be the vectors of $V$ whose entries $2i-1$ and $2i$ are zero. The vector $\eta C+\zeta K$ is in $\ell_i$ if $a_i\,\eta p_i=-\zeta K_{2i-1}$ and
$b_i\,\eta p_i=-\zeta K_{2i}$. So $\zeta\omega_i=0$, which gives a line of $\zeta$, because $\omega_i=a_i\kp_{2i}+b_i\kp_{2i-1}\ne0$, and $\eta p_i$ is then determined. Hence $\ell_i$ has dimension $2$. As in Section~\ref{sec:lines} the lines $C$ and $\ell_i$ of $P(V)$ meet in the point
$\eta p_i=0$, and they span the plane $\zeta\omega_i=0$. So $z(C)$ is the cross-ratio of the four points on $C$ and $\zb(C)$ that of the four planes through $C$. We have $\det(\omega_i,\omega_j)>0$ for $i<j$, so
$\zb(C)>0$, the planes are different, and the rest of the proof in Section~\ref{sec:lines} applies.

By a linear change of the two rows and by scaling we can assume that $p_1,\dots,p_4$ are $(1,0),(1,1),(1,x),(0,1)$ with $x>1$. Then $z=1/(x-1)$, and only a common positive factor of the $a_i,b_i$ is left. So the cell is $\R_{>0}\times(\R_{>0}^8/\R_{>0})$ with
$z$ as the first coordinate. The number $\zb$ depends only on the other coordinates, and it is positive and smooth. So the halves are $0<z<\zb$ and $z>\zb$ over a space diffeomorphic to $\R^7$, and the wall is a graph. Lemma~\ref{lem:tube} gives the claim.
\end{proof}

\lead{The two forms}
Here the obstruction of Theorem~\ref{thm:genus} does not appear. The number $z$ depends only on the plane with the columns $b_ip_i$, and $\zb$ only on the ratios $s_i=a_i/b_i$. So $\cS=\Gr_{>0}(2,4)\times\R_{>0}^4$. Its
canonical form is $\Omega=\frac{dz}z\wedge\theta\wedge\frac{ds_1}{s_1}\wedge\dots\wedge\frac{ds_4}{s_4}$ up to sign, where $\theta$ is the form of the torus of the ratios of $b_1,\dots,b_4$ in the normal form above. Put
\begin{equation}\label{eq:forms}
 \Omega^+=\frac{\zb}{\zb-z}\,\Omega,\qquad \Omega^-=\frac{z}{z-\zb}\,\Omega,\qquad \Omega^++\Omega^-=\Omega .
\end{equation}
The first factor is $1$ for $z=0$ and $0$ for $z=\infty$. So $\Omega^+$ has the residues of $\Omega$ on the two facets with $z=0$, no pole on the two with $z=\infty$, and a new pole on the wall. On the eight facets $s_i=0$ and $s_i=\infty$ its residue is given by
the same formula with $\zb$ restricted to the facet. On the wall the residues of $\Omega^\pm$ are $\theta\wedge\frac{ds_1}{s_1}\wedge\dots\wedge\frac{ds_4}{s_4}$ with opposite signs, because every term of $d\zb$ contains some $ds_i$. The wall is
a graph over a positive torus, and so are its restrictions to the facets $s_i=0$ and $s_i=\infty$. We did not describe all smaller faces, and we did not check that the closures are normal, which \cite{ABL} assumes. So \eqref{eq:forms} gives forms with the right residues on the facets, and we do not claim more.

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The two accompanying programs work with exact fractions and test finitely many examples. One of these tests enters a proof: Theorem~\ref{thm:genus} uses that the cubic of Figure~\ref{fig:face} is smooth. The statement in Theorem~\ref{thm:shape} that the halves are balls was checked by reading only.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}